\documentclass[11pt,a4paper]{article}
\usepackage[left=25mm,right=25mm,top=20mm,bottom=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Fixed-source pure extensions and spectral-bin precision},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\title{Fixed-source pure extensions and spectral-bin precision}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can bounded relative-boost observations be severely ill-conditioned when the source operators, the pure incoming state, and both diagonal spectral laws are held fixed? In a finite full-matrix model, pure extensions of the incoming state form the rays of its represented multiplicity space. We construct one pair of unitary sources for multiplicity two whose entire zero-overlap-conditioned extension fiber has exact deterministic spectral-bin risk $|\cB(P)|\min(h,\delta)$. Here $P$ is a real polynomial of unit short-arc norm, $\cB$ its upper-half coefficient sum, $h$ an explicit coefficient cap, and $\delta$ the absolute noise bound. A Chebyshev choice yields local slope $\frac12\binom{d-1}{(d-1)/2}(d/T)^d(1+O_T(d^{-1}))$ for odd degree $d$ and fixed dimensionless boost range $T$, with saturation $ (2d)^{-1}(1+O_T(d^{-1}))$. This is a fixed-source conditioning result in a stipulated matrix model, not a realization of gravitational matching or gluing.
\end{abstract}

\section{Question and spectral interface}
The null-cone quantization proposal of Chandrasekaran \cite{ch} fixes a pure state of an incoming subalgebra and considers its pure extension to a larger observable algebra. In Sec.~7.1, the comparison of extensions uses an area-changing source $b$ and a relative boost with respect to source $a$. Equation (7.1) there expresses the overlap as a Fourier transform of a cross spectral measure,
\begin{equation}
 \omega(a^\dagger\alpha_\eta(b))=\int
 e^{i\eta(\mathcal A'-\mathcal A)/(8\pi G_N\hbar)}
 \langle a|E(\mathrm d\mathcal A')|b\rangle_\omega ,
 \label{eq:primary}
\end{equation}
where $E$ is the area projection-valued measure (PVM) and $\mathcal A$ is the incoming area. A narrow boost interval on a discrete spectrum can cause large errors when recovering a spectral bin. But examples that simply vary the output vectors, without keeping $a,b$ fixed, do not by themselves demonstrate this issue when comparing extensions of a single incoming state.

We ask whether the bin instability survives with a fixed spectrum, fixed sources and identical pure incoming restriction. Our finite full-matrix model retains \eqref{eq:primary} without imposing the dynamical constraints of Ref.~\cite{ch}.

\section{Pure extensions in a common representation}
Let $\mathcal H$ be a finite-dimensional complex Hilbert space with inner product conjugate-linear in its first argument, $\mathcal M=B(\mathcal H)$, and $\mathcal N\subset\mathcal M$ a unital $*$-subalgebra. If there is an area PVM, assume its projections belong to the center of $\mathcal N$, not merely its commutant.
\begin{lemma}\label{lem:fiber}
For a fixed pure state $\varphi$ on $\mathcal N$, the pure extensions to $\mathcal M$ are the vector states of $\psi\otimes\xi$ in one represented central block $\mathbb C^D\otimes\mathbb C^r$, where the rank-one ray $\psi$ is prescribed and $\xi$ is any unit vector of $\mathbb C^r$. Hence the extension is unique if and only if $r=1$. For $O\in\mathcal M$, its expectation distinguishes some extensions if and only if its compression to this multiplicity space is nonscalar.
\end{lemma}
\begin{proof}
The central minimal projections of the finite-dimensional $*$-algebra split it into simple matrix algebras. In a simple summand take matrix units $e_{ij}$, $1\le i,j\le D$, and let $K=e_{11}\mathcal H$. Their relations yield
\[
 \langle e_{i1}v,e_{j1}w\rangle=\delta_{ij}\langle v,w\rangle,
 \qquad v,w\in K.
\]
Each $e_{i1}$ is onto $e_{ii}\mathcal H$ from $K$, with inverse $e_{1i}$. Since the $e_{ii}$ sum to the block identity, $|i\rangle\otimes v\mapsto e_{i1}v$ is a unitary onto that block. Under it the matrix units act as $|i\rangle\langle j|\otimes I_K$. Consequently
\[
 \mathcal H=\bigoplus_\alpha\bigl(\mathbb C^{D_\alpha}\otimes
 \mathbb C^{r_\alpha}\bigr),\qquad
 \mathcal N=\bigoplus_\alpha(M_{D_\alpha}\otimes I_{r_\alpha}).
\]
Purity rules out a nontrivial central weight distribution or a mixed density within a simple summand, since either would give a nontrivial convex decomposition of $\varphi$. Thus $\varphi$ selects one block and a rank-one state $\psi$ there.

A pure extension on the full matrix algebra has a unit vector $\Omega$. The selected central projection has expectation one, so $\Omega$ belongs to its range. The positive projection $(I_D-|\psi\rangle\langle\psi|)\otimes I_r$ has expectation zero and therefore annihilates $\Omega$. Hence $\Omega=\psi\otimes\xi$, and every such unit vector is indeed an extension. Equality of vector states on $B(\mathcal H)$ is equality of their rays, proving the uniqueness claim. If the area projections are central in $\mathcal N$, the selected block has a single area eigenvalue.

For the last assertion let $J\xi=\psi\otimes\xi$ and $C=J^*OJ$. If the unit-vector expectations of $C$ all equal $c$, homogeneity gives $\langle v,(C-cI)v\rangle=0$ for all $v$. Expanding at $v+w$ and $v+iw$ proves that every matrix element of $C-cI$ vanishes, even if $C$ is non-Hermitian. The converse is immediate.
\end{proof}
Irreducibility of the full representation does not force incoming multiplicity one; conversely, multiplicity greater than one need not distinguish a chosen probe. Further exact constraints may also reduce the fiber.

\section{Fixed sources and exact conditional data}
Fix $A_c>R>0$, $T>0$ and an odd integer $d=2k+1\ge1$, with $N=d+1$ and levels $x_j=-1+2j/d$, $0\le j\le d$. Take arbitrary internal dimension $D\ge1$ and set
\begin{align*}
 \mathcal H&=\mathbb C^N\otimes\mathbb C^D\otimes\mathbb C^2, & E_j&=|j\rangle\langle j|\otimes I_D\otimes I_2,\\
 X&=\sum_{j=0}^d x_j E_j, & \widehat{\mathcal A}&=A_cI+RX .
\end{align*}
The area operator is positive. The incoming algebra is $\bigoplus_{j=0}^d(M_D\otimes I_2)$, block diagonal in the site index. Fix its pure state $\varphi$ at site $0$ and fixed internal unit vector $\psi\in\mathbb C^D$. By Lemma~\ref{lem:fiber} all pure extensions are
\[
 \Omega=|0\rangle\otimes\psi\otimes\xi,\qquad \|\xi\|=1,
\]
with incoming area $\mathcal A=A_c-R$.

Let $P(z)=\sum_{j=0}^d p_jz^j$ be any nonzero polynomial with real coefficients, $P(1)=0$, normalized by $\max_{|t|\le T}|P(e^{2it/d})|=1$. Define
\[
 h=\frac{1}{N\max_j|p_j|},\qquad g_j=Nh p_j,\qquad
 v_j=\sqrt{1-g_j^2}.
\]
Then $|g_j|\le1$, $\sum_j g_j=0$ and $v_j\ge0$. Use the Pauli matrices $\sigma_z=\operatorname{diag}(1,-1)$ and $\sigma_x=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, and set
\begin{equation}
 A=F_N\otimes I_D\otimes I_2,\qquad
 B=\left(\bigoplus_{j=0}^d I_D\otimes W_j\right)A,
 \qquad W_j=g_j\sigma_z+v_j\sigma_x ,
 \label{eq:sources}
\end{equation}
where $(F_N)_{jl}=N^{-1/2}e^{2\pi ijl/N}$. The finite geometric sum gives $F_N^*F_N=I$. Also $W_j^*=W_j$ and $W_j^2=I_2$ by $g_j^2+v_j^2=1$ and the vanishing Pauli anticommutator. Thus both sources are unitary. Importantly the block mask acts \emph{after} the Fourier transform. These operators are common to every extension and independent of the noise and query menu.

For $a=A\Omega$ and $b=B\Omega$ the site components are
\[
 a_j=N^{-1/2}\psi\otimes\xi,\qquad
 b_j=N^{-1/2}\psi\otimes W_j\xi.
\]
Hence the exact diagonal area laws are uniform for every pure extension,
\[
 \|E_ja\|^2=\|E_jb\|^2=1/N .
\]
The cross weights are
\begin{equation}
 \langle a,E_jb\rangle
 =\frac{g_j z_\xi+v_j x_\xi}{N},
 \qquad z_\xi=\langle\xi,\sigma_z\xi\rangle,\quad
 x_\xi=\langle\xi,\sigma_x\xi\rangle .
 \label{eq:weights}
\end{equation}
These are actual cross weights of normalized vectors and an orthogonal PVM, so the local $2\times2$ Gram matrices are positive. We additionally condition on the exact overlap $\langle a,b\rangle=0$. By \eqref{eq:weights} this is $x_\xi\sum_j v_j=0$. When any $v_j>0$ it forces $x_\xi=0$; if all $v_j=0$ the constraint is automatic and the $x_\xi$ contribution vanishes anyway. Thus the entire conditioned fiber has weights
\begin{equation}
 \langle a,E_jb\rangle=rhp_j,\qquad r=z_\xi\in[-1,1].
 \label{eq:r}
\end{equation}
Every $r$ is realized by the pure spinor
\[
 \xi_r=\left(\sqrt{(1+r)/2},\ i\sqrt{(1-r)/2}\right)^\mathsf T .
\]
This shows not only an admissible subfamily for a lower bound, but the complete data--target image for the conditional prior. Without the exact zero-overlap calibration, a second parameter may enter.

\section{Exact minimax risk}
Use the dimensionless boost $t=\eta R/(8\pi G_N\hbar)$. The actual boost conjugation in this model is $e^{itX}B e^{-itX}$, since the constant area cancels. For a vector $\Omega$ in the incoming block $e^{-itX}\Omega=e^{-itx_0}\Omega$. Equations \eqref{eq:sources}--\eqref{eq:r} give
\begin{align*}
 \langle\Omega,A^*e^{itX}B e^{-itX}\Omega\rangle
 &=e^{-itx_0}\sum_{j=0}^d e^{itx_j}rhp_j\\
 &=rhP(e^{2it/d}).
\end{align*}
Multiplying by the known phase $e^{itx_0}=e^{-it}$ preserves the absolute noise disk. The corrected complex signal and the upper-half bin target are therefore
\begin{equation}
 Y_r(t)=rh e^{-it}P(e^{2it/d}),\qquad
 Z_r=\left\langle a,\left(\sum_{j=k+1}^d E_j\right)b\right\rangle
 =rh\cB(P),\quad
 \cB(P)=\sum_{j=k+1}^d p_j.
 \label{eq:data}
\end{equation}
Every observation at an actual tag $t\in[-T,T]$ is $Y_r(t)+e$, with $|e|\le\delta$ arbitrary. Here $\delta\ge0$ is known, and no probabilistic distribution or correlation restriction on the errors is imposed. All the stated exact data, including $P,h$ and the zero overlap, are available. Minimax risk is the smallest worst absolute error in $Z_r$, over all deterministic estimators and legal query designs.
\begin{theorem}\label{thm:risk}
For the fixed model \eqref{eq:sources} on the entire conditioned pure-extension fiber, the minimax risk is exactly
\begin{equation}
 \boxed{\cR_P(\delta)=|\cB(P)|\min(h,\delta).}
 \label{eq:risk}
\end{equation}
The upper bound uses one predetermined tag. The lower bound holds even for the full continuum with pointwise bounded noise, and hence for any adaptive deterministic finite query design.
\end{theorem}
\begin{proof}
Write $u=rh\in[-h,h]$ and $c(t)=e^{-it}P(e^{2it/d})$. The normalization gives a known maximizer $t_*$ with $|c(t_*)|=1$. For $\delta\le h$, estimate $u$ by clipping $\operatorname{Re}(\overline{c(t_*)}y(t_*))$ to $[-h,h]$. The real projected error is at most $\delta$, and clipping cannot increase it. Multiplying the estimate by $\cB(P)$ gives the stated bound. For $\delta\ge h$, the zero estimator gives error at most $h|\cB(P)|$.

For the lower bound choose $r_\pm=\pm\min(1,\delta/h)$. Both corresponding pure states have the same incoming restriction, fixed sources, uniform laws and zero unboosted overlap. Their entire exact signals have modulus at most $\delta$, so noise $-Y_{r_\pm}(t)$ gives the identical zero record everywhere. Any deterministic estimate has error at least half the target separation for one of them, which is precisely \eqref{eq:risk}. Adaptation cannot avoid the common zero transcript.
\end{proof}
The risk vanishes at $\delta=0$: the result is an instability in noisy bounded-boost data, not an exact noiseless alias of different bin targets. The upper bound is attained by a chosen tag, not necessarily every arbitrary prescribed menu, and the claim does not concern complete state tomography.

\section{A short-arc Chebyshev direction}
We now demonstrate the size of the exact risk slope and the cap for a single fixed pair. Keep $T>0$ fixed, require $T/d\le1/4$, and write $s=\sin(T/d)$. Let $u_1,\ldots,u_k$ be the positive zeros of the first-kind Chebyshev polynomial $T_d(v)$, defined by $T_d(\cos\theta)=\cos(d\theta)$. Its zeros occur in pairs and at zero, and the recurrence $T_{n+1}=2vT_n-T_{n-1}$ gives leading coefficient $2^{d-1}$. Thus
\[
 T_d(v)=2^{d-1}v\prod_{l=1}^k(v^2-u_l^2).
\]
Choose the real degree-$d$ polynomial
\begin{equation}
 P_d(z)=\frac{z-1}{2s^d}\prod_{l=1}^k
 \bigl((z-1)^2+4s^2u_l^2z\bigr).
 \label{eq:cheb}
\end{equation}
It vanishes at $1$. Substituting $z=e^{i\theta}$ yields $(z-1)=2ie^{i\theta/2}\sin(\theta/2)$ and each paired factor becomes
$-4e^{i\theta}(\sin^2(\theta/2)-s^2u_l^2)$. The total constant is $i^d2^d$ before division by $2s^d$, giving
\[
 P_d(e^{i\theta})=i^d e^{id\theta/2} T_d\bigl(\sin(\theta/2)/s\bigr).
\]
For $|\theta|\le2T/d$ the Chebyshev argument belongs to $[-1,1]$ and its endpoint modulus is one. This is exactly the arc normalization required above.

\begin{theorem}\label{thm:scale}
For the fixed pair from \eqref{eq:cheb}, define
\[
 K_d=\frac12\binom{d-1}{(d-1)/2}(d/T)^d .
\]
As odd $d\to\infty$ at fixed $T$, the exact local risk slope and saturation satisfy
\begin{align}
 |\cB(P_d)|&=K_d(1+O_T(d^{-1})),\qquad
 h|\cB(P_d)|=\frac{1}{2d}(1+O_T(d^{-1})),\\
 h&=\frac{2\sin(T/d)^d}{N\binom{d}{(d-1)/2}}(1+O_T(d^{-1})).
 \label{eq:sat}
\end{align}
For all sufficiently large odd $d$ depending only on $T$, the small-noise formula
$\cR_{P_d}(\delta)=\delta K_d(1+O_T(d^{-1}))$ holds uniformly for
$0<\delta\le[N(2d/T)^d]^{-1}$ and all $D\ge1$.
\end{theorem}
\begin{proof}
Put $c_l=1-2s^2u_l^2$ and
$S(z)=\prod_l(z^2-2c_lz+1)=\sum_{j=0}^{2k}a_j z^j$.
The assumptions give $0<c_l\le1$. For indices outside $[0,2k]$ set $a_j=0$. Summing the coefficients $a_{j-1}-a_j$ of $(z-1)S$ over $j=k+1,\ldots,d$ telescopes to $a_k$. In particular $\cB(P_d)=a_k/(2s^d)$.

Each factor of $S(-v)$ lies coefficientwise between $c_l(1+v)^2$ and $(1+v)^2$. Multiplying preserves these inequalities by nonnegativity. With $C_d=\prod_l c_l$,
\[
 C_d\binom{2k}{j}\le (-1)^j a_j\le\binom{2k}{j}.
\]
Moreover $0\le1-C_d\le\sum_l(1-c_l)\le2k(T/d)^2=O_T(d^{-1})$. Taking $j=k$ gives
\[
 |\cB(P_d)|=\frac{\binom{2k}{k}}{2s^d}(1+O_T(d^{-1})).
\]
To compute the actual cap, use $-2s^dP_d(-v)=(1+v)S(-v)$. Its largest coefficient is bounded below by $C_d\binom{d}{k}$ and above by $\binom{d}{k}$, by the same coefficientwise comparison with $(1+v)^d$. Thus
\[
 \max_j|[z^j]P_d|=\frac{\binom{d}{k}}{2s^d}(1+O_T(d^{-1})).
\]
The sine Taylor expansion gives $s^{-d}=(d/T)^d(1+O_T(d^{-1}))$, proving the slope formula; inversion gives $h$. The saturation formula uses the exact ratio $\binom{2k}{k}/\binom{2k+1}{k}=(k+1)/(2k+1)$ and $N=2(k+1)$.

The coefficient sum of $-2s^dP_d(-v)$ is at most $2^d$. Consequently
$\max_j|[z^j]P_d|\le 2^d/(2s^d)\le(2d/T)^d$ for sufficiently large odd $d$ at fixed $T$. The specified noise range lies inside $\delta\le h$. Applying Theorem~\ref{thm:risk} proves the uniform statement; no constant depends on $D$ or $\delta$.
\end{proof}
The superexponential slope at fixed $T$ does not entail unbounded absolute errors at fixed noise: the cap shrinks correspondingly, and for this conditional family the saturation is only of order $1/d$. Here the rate is exact for the chosen pair, not an optimization over all fixed unitary pairs.

\section{Scope and physical missing premises}
Equation \eqref{eq:primary} alone does not furnish the matrices \eqref{eq:sources}. In Ref.~\cite{ch}, Sec.~4.5, the GNS state is chosen as a pure extension that also reproduces overlaps of reflected insertions. The full GNS Hilbert space is described as infinite dimensional before restricting clock readings (Eqs.~(4.31)--(4.33)); the dimension argument of Sec.~5.4 uses a clock restriction and gluing (Eqs.~(5.54)--(5.56)). Neither implies that the physical incoming subalgebra has a two-dimensional multiplicity sector or that the chosen Fourier unitary and Pauli masks are admissible gravitational source insertions. A clock compression need not preserve unitarity or the algebra unless the relevant subspace is invariant.

The first missing physical premise is the represented incoming multiplicity in an appropriate full or restricted algebra, or an alternative extension mechanism beyond a fixed finite representation. The second is a common admissible source pair and competing extensions satisfying the same action, reflected-overlap calibrations, matching, gluing and clock conditions. Extra constraints could reduce the extension fiber or render a compressed probe scalar. We also have not derived the stipulated equispaced spectrum from gravity. Thus Sec.~7.1's physical uniqueness question is not answered negatively here.

The extension classification and Chebyshev identities are elementary; the new step is their combination with fixed sources and identical incoming and calibration data. Companion exact rational checks verify polynomial identities, full matrix order and boost phases in examples; they supplement the proofs.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript. The companion diagnostic archive is retained by the author; the proofs are self-contained.

\end{document}